\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{booktabs,array,enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,
 urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}

\numberwithin{equation}{section}
\newtheorem{introtheorem}{Theorem}
\makeatletter
\renewcommand{\theintrotheorem}{\ifnum\value{introtheorem}>104 D\@Alph{\numexpr\value{introtheorem}-104\relax}\else\ifnum\value{introtheorem}>78 C\@Alph{\numexpr\value{introtheorem}-78\relax}\else\ifnum\value{introtheorem}>52 B\@Alph{\numexpr\value{introtheorem}-52\relax}\else\ifnum\value{introtheorem}>26 A\@Alph{\numexpr\value{introtheorem}-26\relax}\else\Alph{introtheorem}\fi\fi\fi\fi}
\makeatother
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newtheorem{ex}[thm]{Example}

\theoremstyle{remark}

\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\cC}{\mathcal C}
\newcommand{\cD}{\mathcal D}
\newcommand{\one}{\mathbf 1}
\newcommand{\Sp}{\mathsf S}

\newcommand{\ord}{\preccurlyeq}
\newcommand{\bp}{\boxtimes}

\newcommand{\ch}{\operatorname{Hom}}

\newcommand{\prooflink}[1]{\unskip\nobreak\hfill\penalty50\hbox{}\nobreak\hfill\mbox{\textup{\hyperref[#1]{Proof in \S\ref*{#1}.}}}\parfillskip=0pt\finalhyphendemerits=0\par}
\newcommand{\OAI}[1]{\href{https://github.com/openai/math/blob/main/preprints/#1/paper.pdf}{OpenAI Math Release}}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\setlist[enumerate]{leftmargin=*,itemsep=2pt}
\newtheorem{introcorollary}[introtheorem]{Corollary}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\At}{\mathcal A}
\newcommand{\Det}{\mathcal D}
\newcommand{\Frag}{\mathcal F}
\title[Reconstruction by tensor restriction]{Three-site reconstruction, trace quotients and extensions in exact tensor restriction}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\date{2 January 2027}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\pt}{\mathrm{pt}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\Neg}{\mathcal N}
\newcommand{\II}{\mathcal I}
\newcommand{\UU}{\mathcal U}

\makeatletter
\def\@setauthors{\begingroup\normalfont\centering
  \begin{tabular}{@{}c@{\hspace{2.7em}}c@{}}
  \textsc{Santiago Pineda Montoya}&\textsc{Vedran Men{\dj}u\v{s}i\'c}\\[2pt]
  \small Colombia&\small Croatia
  \end{tabular}\par\nobreak\vspace{5pt}
  {\small\scshape Research manuscript\par}\endgroup}
\makeatother
\hypersetup{pdfauthor={Santiago Pineda Montoya and Vedran Menđušić},pdftitle={Three-site reconstruction, trace quotients and extensions in exact tensor restriction}}
\begin{document}
\begin{abstract}
Exact restriction compares states by local morphisms. We show how three sites and partial direct sum recover the ground field and the grading group from states bounded by fifteen homogeneous simple summands. Ten suffice for a nontrivial grading. For symmetric graded models we detect the diagonal of the crossing and determine the elementary theory of the bounded fragments. In neutral Tannakian categories we first extract sums of invertible objects. This gives reconstruction of the field and Picard group with forty-five unit summands. We identify the trace quotient by scalar tests and the nonzero unit interval by subfunctors of an extension functor. These constructions distinguish information lost by semisimplification. We derive drops of simultaneous higher Chow degrees under the stated external degree theorems and give a separate construction in mixed Hodge structures.
\end{abstract}
\maketitle
\begingroup\small\tableofcontents\endgroup
\section{Introduction}
There are two ways to probe a state using the tensor unit. One can test whether a local map detects the state, or ask whether the unit can produce it. The former procedure leads to the trace quotient. The latter retains the order of extensions. The common reconstruction problem is to recover structure before choosing coordinates. We first treat graded spaces, where a three-position configuration constructs coordinates, and then recover precisely the graded part required for this construction in a neutral Tannakian category.

Theorems~\ref{A}--\ref{D} address bounded graded restriction. Theorems~\ref{uA} and~\ref{uB} lead to Corollary~\ref{uC} by applying the graded result to the extracted objects. Theorems~\ref{uD} and~\ref{uE} instead concern extensions. Only the arithmetic interpretation of the last construction needs the quoted external degree results. The symbol $\one$ denotes the tensor unit or its associated unit state, as specified by the ambient category. We distinguish the bound on simple summands in the graded category from the bound on copies of the unit in the extraction step.
\subsection{Reconstructing graded spaces}
Suppose that the available data specify which states can be obtained by
independent local maps, and how to put states in direct sum. Can one
read the field from these data if no scalar is named? Can one determine
the exchange sign of a homogeneous object by making only three-site
comparisons? Both questions arise in categorical arithmetic tensor
geometry. For a nonzero abelian grading the four-site reconstruction
in \cite[Theorem~20.1 and Corollary~20.8]{prev} uses four positions to
compare rectangles. The three-site test in \cite[Theorem~J]{prev}
retains labelled arrays and assumes a torsion grading. The first
question of \cite[\S21]{prev} asks for reconstruction at three sites
without the labels.

We give an affirmative answer. The field is visible even for the
two-element grading group. One can therefore dispense with a large
supply of degrees in the projective argument. A second calculation
detects the diagonal of the crossing using three edges of a triangle.
It requires neither an asymptotic spectrum nor a conjectural exponent.
The direct sum and tensor product are those of the restriction
formalism associated with Strassen's spectrum \cite{str}, with the
grading imposed on each local map. The conclusion uses exact
restriction throughout.

\subsection{Conventions and main results}
Let $K$ be any field and $G$ any group with identity $e$.
At each of the three sites take a finite-dimensional $G$-graded
$K$-space. A state is a tensor supported on words in
\[
 L=\{(a,b,c)\in G^3:abc=e\}.
\]
Only finitely many homogeneous spaces occur in each state. Write
$X\ord Y$ if $X$ is obtained from $Y$ by one degree-preserving linear
map at each site. We identify states which restrict to each other.
The direct sum $X\oplus Y$ puts the tensors in the two diagonal
blocks of the three local direct sums. The zero state is denoted by
$0$. Write $E_w$ for a nonzero simple state of word $w\in L$.
For a fixed positive integer $h$ let $\At_h(K,G)$ consist of the classes
below a direct sum of at most $h$ such states, with repeats allowed.
We retain $0$, the order and the graph of direct sum when its
result lies in the fragment. No words or sites are named.

\begin{introtheorem}[Additive reconstruction]\label{A}
For any $h\ge10$, fields $K,K'$ and nontrivial groups $G,G'$,
\[
 \At_h(K,G)\cong\At_h(K',G')
 \quad\Longleftrightarrow\quad K\cong K'\ \text{and}\ G\cong G'.
\]
The field is recovered from a projective plane definable with a
finite choice of parameters. The group is recovered from three
partitions of the minimal nonzero classes.\prooflink{plane}
\end{introtheorem}

For the multiplicative statement use additive notation for an abelian
$G$ and let $b:G\times G\to K^\times$ be a bicharacter with
$b(u,v)b(v,u)=1$. This is symmetry of the crossing, which interchanges
two homogeneous vectors of degrees $u,v$ with factor $b(u,v)$.
Set $q_b(u)=b(u,u)$ and $H_b=\ker q_b$. Indeed $q_b$ is a character
with values in $\{1,-1\}$, since the cross terms in $q_b(u+v)$ cancel.
The product $X\bp_b Y$ regroups the two copies of each site, adding
degrees. On input words $a,d$ its coefficient multiplier is
\[
                   \prod_{i>j} b(a_i,d_j).
\]
Write $\Frag_h(K,G,b)$ for $\At_h$ with the unit $E_{(0,0,0)}$ and
the partial product. Denote by $\Det_h$ the reduct that keeps zero, order, partial sum and the unit. Of the product it retains only the squaring relation on states below a sum of at most three atoms. Here an atom means a minimal nonzero class.

\begin{introtheorem}[Reconstruction of symmetry]\label{B}
For $h\ge10$ and nonzero abelian gradings, the following conditions
are equivalent.
\begin{enumerate}
\item The structures $\Det_h$ are isomorphic.
\item There are isomorphisms $\sigma:K\to K'$ and $\tau:G\to G'$
such that
\[ q_{b'}(\tau u)=\sigma(q_b(u))\qquad(u\in G). \]
\item The categories of finite-dimensional graded vector spaces with
the given symmetries are additively and symmetrically monoidally
equivalent, allowing transport of scalars.
\item The full ordered semirings of three-site states are isomorphic.
\item The structures $\Frag_h$ are isomorphic.
\end{enumerate}
Two sites do not suffice in general.\prooflink{sign}
\end{introtheorem}

The two interpretations also control logical complexity.
Write $\operatorname{Th}$ for complete first-order theory in the
displayed finite languages, using the ring and group languages for
fields and groups. Write $\equiv_T$ for mutual Turing reducibility and
$\oplus_T$ for the join of two sets of sentences, with their language
tags retained.

\begin{introtheorem}[Theories of bounded fragments]\label{C}
For fixed $h\ge10$ and the groups of Theorems~\ref{A} and~\ref{B},
\begin{align*}
 \operatorname{Th}(\At_h)&\equiv_T
 \operatorname{Th}(K)\oplus_T\operatorname{Th}(G),\\
 \operatorname{Th}(\Det_h)\equiv_T\operatorname{Th}(\Frag_h)
 &\equiv_T\operatorname{Th}(K)\oplus_T\operatorname{Th}(G,H_b).
\end{align*}
In each case two fragments of the same kind are elementarily equivalent
exactly when the corresponding field and group structures are separately
elementarily equivalent. In particular the additive fragment over
$\mathbb Q$ has undecidable first-order theory for every nontrivial
grading group.\prooflink{logic}
\end{introtheorem}

The last assertion concerns formulas with quantifiers over conversion
classes. It leaves the decision problem for an individual comparison
of two specified rational arrays untouched.

The preceding labels are absent for ordinary ungraded tensors. A second construction distinguishes five positions by using matrix ranks as multiplicities. It gives a uniform answer including fields of characteristic two.

\begin{introtheorem}[Ungraded reconstruction]\label{D}
Let $h\ge15$. For the trivial grading the additive fragment alone satisfies
\[
 \At_h(K,\{e\})\cong\At_h(K',\{e\})
 \ \Longleftrightarrow\ K\cong K',\qquad
 \operatorname{Th}(\At_h(K,\{e\}))\equiv_T\operatorname{Th}(K).
\]
Consequently Theorems~\ref{A}--\ref{C} hold for all groups in their respective settings at this bound, with the projective plane replaced in the trivial case by labelled configurations on a line. In particular the ordinary three-tensor fragment over $\Q$ has undecidable first-order theory.\prooflink{pencils}
\end{introtheorem}

\section{Graded reconstruction strategy}
We extract the three families of equal-coordinate sets by testing
configurations with at most three words. Two marked vectors then
remove diagonal changes of basis from a three-dimensional slice space.
For symmetry we use the orbit of a line at a vertex of a triangle.
The two branches agree on the recovered site labels.

\begin{center}
\begin{tikzpicture}[>=Stealth,n/.style={draw,rounded corners,align=center,font=\small,inner sep=4pt,text width=36mm},r/.style={n,thick,fill=black!6},ext/.style={n,dashed,draw=citeblue}]
\node[n] (d) at (0,0) {Deletion and atoms\\Lemma~\ref{del}};
\node[n] (g) at (0,-1.55) {Directions and group\\Lemma~\ref{net}};
\node[n] (m) at (-4.65,-1.55) {Matrix labels\\Lemma~\ref{pair}};
\node[n] (l) at (-4.65,-3.15) {Marked subspaces\\Lemma~\ref{marks}};
\node[n] (p) at (-4.65,-4.75) {Plane recognition\\Lemma~\ref{rec}};
\node[r] (a) at (-4.65,-6.35) {Field and group\\Theorem~\ref{A}};
\node[n] (t) at (0,-3.15) {Triangle test\\Lemma~\ref{tri}};
\node[n] (e) at (0,-4.75) {Change of crossing\\Lemma~\ref{gauge}};
\node[r] (b) at (0,-6.35) {Symmetric models\\Theorem~\ref{B}};
\node[n] (u) at (4.65,0) {Weighted pencils\\Lemma~\ref{pmark}};
\node[r] (v) at (4.65,-1.55) {Ungraded field\\Theorem~\ref{D}};
\draw[->] (d.east)--(u.west);
\draw[->] (u)--(v);
\node[n] (f) at (4.65,-4.75) {Bounded coding\\Lemma~\ref{coding}};
\node[ext] (j) at (4.65,-6.35) {Rational arithmetic\\\cite[Theorem~3.1]{jr}};
\node[r] (c) at (0,-8) {Theory and decision\\Theorem~\ref{C}};
\foreach \x/\y in {d/g,d/m,g/m,m/l,l/p,p/a,g/t,e/b,a/b,b/c,j/c}{\draw[->] (\x)--(\y);}
\draw[->] (t.east) -- ++(.45,0) |- ([yshift=2.5mm]b.east);
\draw[->] (f.north)--(v.south);
\draw[->] (e.east) -- (f.west);
\draw[->] (f.east) -- ++(.4,0) |- (c.east);
\draw[->] (a.south) |- (c.west);
\end{tikzpicture}
\end{center}
Heavy boxes indicate main statements. The dashed input is used only
for the example over $\mathbb Q$. The arguments for the geometric
coordinatization and for the change of crossing are included.

\section{Atoms, directions and matrix labels}\label{labels}
We first describe which parts of an array can be recovered from the
order. An occurrence of a degree at one site has to be distinguished
from its occurrence at a different site.

\begin{lem}[Intrinsic deletion]\label{del}
The atoms are the $E_w$. For a state $x$ bounded by
$\bigoplus_{w\in W} n_w E_w$ with positive $n_w$ and $\sum n_w\le h$,
the class $x|_V$ obtained by retaining just the words of $V\subset W$
is definable from $x$, the words and these bounds.
\end{lem}
\begin{proof}
A nonzero block has a nonzero entry in homogeneous bases. Projecting
onto the three corresponding coordinates gives the atom of its word.
Conversely a single homogeneous simple state produces only its own
class and zero. Thus the atoms below a state give exactly its support.

In each local space discard the complement of the flattening image,
the span of the contractions at that site. This image is graded since
the other two degrees determine the third. Homogeneous projections and
inclusions give mutual restrictions with the reduced tensor. A local
restriction must map each image onto a space containing the new image,
by first pulling back the contractions. For mutual restrictions the
dimensions agree, so on the reduced spaces the maps are isomorphisms.

To retain $V$ take the least $y\ord\bigoplus_{w\in V}n_w E_w$ such that
\[
                 x\ord y\oplus\bigoplus_{w\in W\setminus V}n_wE_w.
\]
The actual retained array qualifies. In the given decomposition,
map the retained array into the original spaces by inclusion. For
each omitted summand use the original three local maps on that
summand and combine the maps out of the direct sums. Conversely,
the maps from any candidate must give exactly the retained array on
$V$, since the omitted summands have disjoint word support.
The right side stays within the bound. This is the block version of
the deletion observation in \cite[\S20]{prev}.
\end{proof}

In particular the states with a given finite support $W$ below the sum
of its distinct atoms are configurations of one simple term per word.
The local vectors are arbitrary, since the summands in the source
are independent. We use the word \emph{direction} for one of the three
partitions obtained by fixing a coordinate.

\begin{lem}[Directions and the group]\label{net}
The additive fragment recovers the three directions up to permutation,
and a group isomorphic to $G$. In the abelian case every isomorphism
fixing the origin word, after permuting sites, acts on words by the
same group isomorphism at all sites.
\end{lem}
\begin{proof}
Two distinct words share at most one coordinate. On their two-word
configurations there is a single class if they have none, and a chain
of two classes otherwise. In the latter case the shared vectors are
either proportional or independent. Nonshared degrees permit all
coefficient adjustments. Thus the order detects agreement somewhere.

Three distinct words share a coordinate precisely when two strictly
comparable configurations on them can have identical deletions to
each of the three pairs. If there is a common coordinate, take
three independent vectors there and project them onto three distinct
lines of a plane. Such lines exist even over the binary field. No
other site has a repeated degree. Conversely, with no common
coordinate each local degree occurs at most twice. All local line
configurations are then fixed up to isomorphism by their pair data.
Coefficients can be adjusted individually if some site has three
different degrees. Otherwise each site singles out one word. At least
two distinct words are singled out, since the remaining pair would
otherwise be identical. One common scaling and scalings at two private
degrees suffice. The configurations therefore coincide.

A pair sharing a coordinate now defines a line consisting of that pair
and all its common-coordinate triples. For $|G|=2$ these lines have
only the original pair. Lines in the same direction are equal or
disjoint, and two lines in different directions meet in a unique word
by the equation $abc=e$. This identifies the directions.

The three sets of lines carry the ternary relation of concurrence,
hence the group table up to independent relabellings. Here is the
normalization, a special case of the group isotopy argument of
Albert \cite{albert}. Cyclic permutations preserve the equation and
reversing the order together with inverting all entries preserves it
as well. We may therefore order the directions arbitrarily. Choose
an origin word $(a_0,b_0,c_0)$. With first and second coordinates
$x,y$ write $D(x,y)$ for the third line, labelled in coordinates by
$(xy)^{-1}$. On third lines define
\[
              D(x,b_0)\star D(a_0,y)=D(x,y).
\]
Both input parametrizations are bijections. Identifying the third
line $z$ with $z^{-1}$, the law is $u\star v=u(a_0b_0)^{-1}v$.
Left translation by $(a_0b_0)^{-1}$ identifies it with $G$.
For an abelian group with origin fixed, the coordinate bijections
$f_i$ send zero to zero and satisfy
$f_1(x)+f_2(y)+f_3(-x-y)=0$. Setting each input separately to zero
then gives $f_1=f_2$ additive and $f_3=f_1$.
\end{proof}

We will specify matrix blocks at an atom without referring to named
bases. Call a state at a single word a matrix of rank $r$ on two
chosen sites if it is a matrix of rank $r$ there times a vector on
the remaining site.

\begin{lem}[Matrix labels]\label{pair}
Single-word matrix classes of ranks $2$ and $3$ on specified sites
are recognizable, up to the common permutation of the directions.
\end{lem}
\begin{proof}
A matrix of rank $r$ has a chain of exactly $r$ nonzero classes below
it. A tensor of local ranks at least two on all three sites has
a rank-two matrix restriction on each pair. In fact if every slice
on a given pair has rank at most one, the space of slices has either
a common left line or a common right line. To see this, fix a nonzero
slice $u\otimes v$. Every other nonzero slice shares one of its
lines, since otherwise the sum has rank two. Slices sharing only the
left and only the right line cannot both occur, by the same sum test.
This contradicts the two local ranks. Thus the lower set in this case
contains incomparable matrices. A tensor with a local rank one is
already a matrix. This proves the chain test.

For adjacent words, fix at each one of the three rank-two matrix
classes. Consider all gluings bounded by the sum with both blocks
unchanged, using Lemma~\ref{del}. If the shared site has dimensions
$d,d'$ in the two blocks, the classes are indexed by the dimension
of the intersection of the two spans, from zero to $\min(d,d')$.
Indeed any two pairs of subspaces with the same dimensions and
intersection are identified by a basis change. Arbitrary changes
on these spans can be compensated on the unshared matrix partners,
or by scalar changes on an unshared site for a line. This proves
the count including the two extreme cases. Exactly two of the three
choices at the first word admit a choice at the second giving three
classes. The excluded class has the shared site as its rank-one
site. Testing a rank-three matrix against a labelled rank-two one
with shared dimension two distinguishes dimension one from three
in the same way. Each site has a neighbouring word since $G$ is
nontrivial.
\end{proof}

\section{A projective plane from three matrix blocks}\label{plane}
A stabilizer may identify distinct vectors, and its orbits on subspaces
need not give a projective plane. We choose a tensor whose remaining
ambiguity is small enough to recognize exactly when incidence survives.

Choose a central word $o$ and words $z_i$ sharing with $o$ just
coordinate $i$, one for each $1\le i\le3$. At $o$ take the direct sum
$T$ of the rank $1,2,3$ matrices on sites two and three.
By Lemma~\ref{pair} this is specified intrinsically. In its reduced
spaces $A,B,C$ we may write
\[
 T=\sum_{i=1}^3 e_i\otimes I_i,\qquad
 A=K^3,\quad B=\bigoplus_{i=1}^3 B_i,\quad
 C=\bigoplus_{i=1}^3 B_i^*,\qquad B_i=K^i,
\]
where $I_i$ is the identity tensor of $B_i$. Call the extra
blocks at $z_i$ marks. At $z_2,z_3$ take simple marks, and at
$z_1$ use either a simple mark or a rank-two matrix on sites one
and two. Insist that deleting $o$ give the direct sum of the three
marks. Equivalently, all spans of different marks at a common site
and degree are mutually independent. Indeed the flattening image
there is the sum of the individual images, since the complementary
degree pairs are distinct. Its dimension for a direct sum forces
independence. Conversely independence gives the direct sum description.
Thus even a binary grading permits this construction.

Fix the class $P$ consisting of the central block and the two
simple marks at $z_2,z_3$ with the stated independence.
At their central degrees these marks give nonzero vectors $v,w$
at sites two and three, respectively. Each may lie outside the
corresponding span $B$ or $C$. For $r=1,2$ consider the classes
with the prescribed rank $r$ mark at $z_1$ that give $P$ when
that mark is deleted. Use the bounds $6,1,1,r$ on the blocks
and require each single block to have its specified class.
Keep the minimal classes in each of these two sets separately.
A retained point ($r=1$) is incident to a retained line
($r=2$) when the former restricts from the latter.

\begin{lem}[Marked subspaces]\label{marks}
Put $D(P)=\varnothing$ if at least one of $v,w$ is outside
$B,C$, respectively. Otherwise write $v=(v_i)$, $w=(w_i)$ and put
\[
              D(P)=\{i:w_i(v_i)\ne0\}.
\]
The incidence structure just constructed is the orbit incidence on
one- and two-dimensional subspaces of $A$ under the group
\[
  H_D=\{\operatorname{diag}(a_1,a_2,a_3):a_i\in K^\times,\ 
                 a_i=a_j\text{ for all }i,j\in D(P)\}.
\]
Incidence means that a pair of incident representatives exists.
\end{lem}
\begin{proof}
The span of the slices of $T$ on $B,C$ consists of matrices
$\sum x_i I_i$ of rank $\sum_{x_i\ne0}i$. Rank one determines the
first axis, rank two the second, and rank three outside the span of
those axes the third. Thus a stabilizer preserves all three separately.
Taking their images on both matrix legs forces preservation of
$B_i$ and $B_i^*$. The action on $A$ is diagonal and the two other
actions have the form
\[
                L_i,\qquad a_i^{-1} L_i^{-t}
                   \quad(L_i\in\GL(B_i)).
\]
This follows by inserting these maps in $e_i\otimes I_i$ and
solving the matrix identity. For an interior pair of marks the
conditions are
\[
        L_i v_i=\lambda v_i,\qquad
        w_i L_i=(\mu a_i)^{-1}w_i
\]
for common nonzero $\lambda,\mu$. Pairing proves the required equality
of the $a_i$ on $D(P)$. Conversely choose $\lambda,\mu$ with
$\lambda\mu a_i=1$ there, with no constraint if $D(P)$ is empty.
When the pairing is nonzero take $L_i=\lambda I_i$.
For a nonzero vector in the kernel of a nonzero covector, use
$\lambda$ on the kernel and $(\mu a_i)^{-1}$ on a complementary
line. If just one is nonzero use the scalar prescribed by that one,
and if both vanish use the identity. When a mark lies outside the
central span, its image is freely prescribed on a complementary
line. At most one set of interior equations remains, and each
$a_i$ is then free. The noncentral spaces can absorb the multipliers
on the simple terms independently. This proves the stabilizer assertion.

For the variable mark let $U$ be its $r$-dimensional span at site one
in the central degree. Its other legs are independent of every other
mark at noncentral degrees, so arbitrary changes on $U$ are compensated
on the other matrix leg, or by a rescaling for $r=1$. If $U$ is not
contained in $A$, keep $A$ fixed and send a basis of $U$ modulo
$U\cap A$ to independent vectors in $A$ modulo this intersection.
There is room since $r\le2$. This is a strict restriction since
$\dim(A+U)$ drops. If $U\subseteq A$, a restriction preserving $P$
acts by an isomorphism on its reduced spaces. After identifying the
copies of $P$ it therefore acts on $A$ by $H_D$. For a fixed rank
the new subspace must equal the image of $U$, so these classes
are minimal. For a drop to rank one the new line must lie in that
image. Every such line is realizable by a linear functional on the
other matrix leg, chosen independently of the other marks. This
proves the incidence assertion.
\end{proof}

The number of points on a line distinguishes the relevant quotient
without reference to any particular coordinate.

\begin{lem}[Plane recognition]\label{rec}
Accept $P$ if either every line has exactly three points or every
line has at least four points. An accepted choice exists, and for
each accepted choice the incidence structure is $\mathbb P^2(K)$.
\end{lem}
\begin{proof}
Taking the first basis vector and its dual in each block gives
$D(P)=\{1,2,3\}$. Then the action is scalar. Over $\mathbb F_2$
every diagonal action is trivial. In either case the usual plane
occurs, with $|K|+1$ points per line for finite $K$, and infinitely
many for infinite $K$.

Assume $|K|>2$. If $|D(P)|=2$, the coordinate line joining the
tied indices has at least four distinct point orbits, whereas a
coordinate line joining a tied and a free index has exactly three,
given by the two axes and the mixed points. If $|D(P)|\le1$,
the point orbits are the seven nonempty supports.
A coordinate line has three. The line $x_1+x_2+x_3=0$ has all
three two-element supports and also the full support, since
there exists $t\ne0,-1$ and we can use $(1,t,-1-t)$.
Its orbit has exactly those four incident point orbits.
Both nontrivial quotients fail the test.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{A}]
The construction used at most $6+1+1+2=10$ summands at any time.
Every intermediate deletion and every comparison constructing $P$
uses the same bounds. We spell out the classical coordinatization of
the recovered plane. Choose a line at infinity, an affine origin,
two distinct ordered directions $X,Y$ at infinity and an affine
point $D$ off both axes through the origin. Linear coordinates
followed by two rescalings send this frame to the usual axes and
$D=(1,1)$. Elements of the field are the affine points $(x,0)$.
The vertical through $(x,0)$ meets the diagonal through $D$ at
$(x,x)$, and horizontal projection identifies that point with
$(0,x)$. Horizontal and vertical lines thus construct $(x,y)$.
The parallel through it to the line joining $(1,0)$ to $(0,1)$
meets the first axis at $(x+y,0)$. Intersect the line from the
origin to $(1,y)$ with the vertical of $x$ to obtain $(x,xy)$.
Reading the ordinate gives multiplication. All these operations
are incidence constructions, including when $x$ or $y$ is zero.
The argument works unchanged in characteristic two. Hence all
accepted parameters give a copy of $K$. The group is recovered by
Lemma~\ref{net}. Conversely transporting vector spaces and local
maps by the two isomorphisms transports the restrictions and all
partial sums, proving Theorem~\ref{A}.
\end{proof}

\section{The exchange sign on a triangle}\label{sign}
We now use a square. A test on two words alone allows independent
changes of basis at the endpoints. A third edge makes an inverse
pairing observable. Throughout this section the group is abelian.

\begin{lem}[Triangle test]\label{tri}
Fix $g\ne0$. In characteristic different from two there is a
definable family of restrictions of a subarray of a three-term square
with exactly two classes if $q_b(g)=1$ and one if $q_b(g)=-1$.
In characteristic two it always has one class.
\end{lem}
\begin{proof}
Write $p_i$ for the tuple with $g$ at site $i$ and zero elsewhere,
and $u_i=p_i-p_3$. The $p_i$ are just notation for the computation.
The balanced words $u_i$ are definable after choosing directions
and $g$ using Lemma~\ref{net} with the origin given by the unit.
Take the least configuration on the three $u_i$ below their sum.
It has one line per degree per site. Indeed all pair restrictions
are minimal and each coefficient can be rescaled at its private
degree. This configuration is a restriction of all the others by
mapping the two repeated vectors at each site to the same vector,
choosing proportional factors as necessary and correcting coefficients
at private degrees.

Square it and keep only the words $u_i+u_j$ for $i<j$. These are
distinct from one another and from all $2u_i$, even if $2g=0$.
Lemma~\ref{del} applies with two terms per mixed word and with the
three remaining terms counted with their multiplicities, hence nine
in total. At a site occurring in an edge there are two local basis
vectors, according as the excitation occurs in the first or second
copy. At the remaining site there is a single unexcited vector in
a different degree. With $s=q_b(g)$, the matrix on every edge
in increasing site order is
\[
                         J_s=\begin{pmatrix}0&1\\s&0\end{pmatrix}.
\]
In fact the crossing on $p_i,p_j$ contributes $s$ precisely when
$i>j$. Replacing both by $u_i,u_j$ multiplies the coefficient by
a constant and a function of $i$ times a function of $j$. Rescale
the first-copy and second-copy local excitation vectors separately
to absorb these factors. This normalizes all three edges at once.

Consider restrictions retaining rank two on edge $23$ and nonzero
simple terms on edges $12,13$. These requirements are intrinsic
by single-block deletion, with two terms per edge. The local maps
at sites two and three on the active planes must be invertible onto
their images. The map at site one must have rank one, so in a
basis of its image it is a row $\ell=(x,y)\ne0$. The two remaining
lines at sites two and three are represented by $v=J_s^t\ell^t$
and $w=J_s^t\ell^t$, respectively. For general invertible changes
of bases $L,R$, the triple of data transforms as
\[
                   (v,w,J_s)\mapsto (Lv,Rw,LJ_s R^t).
\]
Each edge coefficient can also be scaled freely at its unexcited
site. Thus the vanishing of $w^tJ_s^{-1}v$ is intrinsic.
It is complete: identifying the third space with the dual of
the second by the invertible edge, the residual action is that
of a general linear group on a line and a covector line. A basis
starting on the first line, with the second vector in the kernel
in the nonvanishing case or outside it in the vanishing case,
identifies every pair of a given type. Directly,
\[
                 w^tJ_s^{-1}v=(1+s)xy.
\]
The rows $(1,0)$ and $(1,1)$ realize the two possible values of
the vanishing test whenever $1+s\ne0$. This proves the lemma.
\end{proof}

Only the diagonal is required for classification. We recall the
strict-associator argument of \cite[Proposition~19.4]{prev} in the
context of the Eilenberg--Mac Lane classification discussed by
Braunling \cite{braun}.

\begin{lem}[Change of crossing]\label{gauge}
For the same field and abelian grading group, two symmetric crossings
$b,c$ with equal diagonal are related by a monoidal change of tensor
coordinates. In particular one may choose the representative
\[
 c(x,y)=(-1)^{\chi(x)\chi(y)},\qquad
 \chi(x)=\mathbf1_{\{x\notin H_b\}}.
\]
\end{lem}
\begin{proof}
The quotient $c/b$ is an alternating bicharacter. Pull it back along
a free abelian presentation $F\to G$ with kernel $R$. On an ordered
basis take the bicharacter $\alpha$ equal to that pullback strictly
above the diagonal and one elsewhere. Its commutator is the pullback.
On $K^\times\times F$ use multiplication
$(u,x)(v,y)=(uv\alpha(x,y),x+y)$. Bilinearity gives associativity.
The inverse image of $R$ is central, and since a subgroup of a free
abelian group is free, lifting a basis of $R$ gives a section on it.
Quotienting by the image leaves a central extension of $G$ with
kernel $K^\times$. A normalized set section $s_0$ gives scalars
$J(x,y)=s_0(x)s_0(y)s_0(x+y)^{-1}$ satisfying
\[
 J(x,y)J(x+y,z)=J(y,z)J(x,y+z),\qquad
 J(x,y)b(x,y)=c(x,y)J(y,x).
\]
These are the associativity and crossing conditions for the identity
functor from the first category to the second with tensor constraint
$J$. Its inverse uses the reciprocal constraint. The displayed choice
of $c$ works since $\chi$ is additive modulo two, including the
trivial character in characteristic two.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{B}]
An isomorphism in (i) recovers the field by Theorem~\ref{A}.
The origin and Lemma~\ref{net} give the common group isomorphism
on the sites. The triangle calculation holds in any ordering of
the directions: permuting sites via the given symmetry transports
products by the coherence identities, or one can choose the
apex in any position and transpose the reversed edges, which
only changes them by scalar factors. Thus it recovers the kernel
of the diagonal and hence the diagonal itself. In characteristic
two the diagonal is one because $t^2=1$ has only that root.
This proves (ii). Transport the scalars and grading, then apply
Lemma~\ref{gauge} to obtain (iii). An additive symmetric monoidal
equivalence transports states, local maps, direct sums and the
interleaving used in products. A quasi-inverse reflects the order,
giving (iv). Atoms and sums are intrinsic, so (iv) implies (v)
and (v) implies (i).

At two sites the ranks on words $(g,-g)$ determine the entire
class. Under product, each pair of matrix blocks acquires just a
nonzero scalar, and blocks with a common total degree form a direct
sum. Thus the ordered semiring is the convolution semiring of
finitely supported nonnegative integer functions on $G$ with
pointwise order. Over $\mathbb Q$ the ordinary and sign crossings
on $\mathbb Z/2$ have this same two-site structure. Their unique
nonidentity invertible simple has different self-interchanges,
which an additive symmetric equivalence would preserve. This
completes Theorem~\ref{B}.
\end{proof}

\section{Logical complexity at bounded size}\label{logic}
The bound controls the size of representatives, even over infinite
groups. We use the ring and group as separate sorts, without
primitive relations between them.

\begin{lem}[Bounded coding]\label{coding}
For each fixed $h$ the additive structure is effectively interpretable
using $K,G$ with equality of codes taken modulo mutual restriction.
For the two multiplicative structures it suffices to add the subgroup
predicate $H_b$.
\end{lem}
\begin{proof}
At each site use at most $h$ basis vectors with a group element
attached to each. This suffices by taking reduced spaces of a
restriction of a sum of $h$ atoms. For a fixed size triple the array
entries are field variables, with entries zero whenever the word
equation fails. To require the bound, quantify at most $h$ triples
of vectors, each supported on one balanced word, and impose equality
with the sum of their simple tensors. One may instead pad by zero
terms and unused basis vectors. All choices are expressed by finite
conjunctions and disjunctions of group equalities and polynomial
equations. The relation $X\ord Y$ quantifies three matrices with
entries zero for unequal degrees and imposes the coefficient equations
of the multilinear map. Mutual restriction is therefore definable and
so is equality with the direct sum, whose intermediate dimensions are
at most $2h$. A product can be compared to a representative using
at most $h^2$ intermediate dimensions. By Lemma~\ref{gauge} the
model with the sign crossing is isomorphic to the given one. Its
multipliers require only finitely many membership tests in $H_b$
and the field constants $1,-1$. The predicates for the partial
operations compare the resulting arrays by mutual restriction
to a code within the bound. This proves the claimed translations.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{C}]
All choices in Lemmas~\ref{del}--\ref{rec} have fixed finite
descriptions. For instance, an axis line of words is coded by an
adjacent pair. Membership is given by equality to an endpoint or
the triple test, and two codes agree when their membership predicates
agree. Disjointness or equality codes parallelism. A direction may
be named by any line in it. Minima and exact finite cardinalities in
the marking tests are first-order conditions. The affine construction
uses intersections and joins of two distinct elements with the given
incidences, and a parallel through a point is specified by its point
at infinity. Quantify an accepted choice of parameters and then
translate the desired field sentence using that frame. All accepted
choices yield the same truth value. The same applies to group
sentences with the origin and ordered directions of Lemma~\ref{net}.
With the unit specified one can name the third line through the given
origin with label $-g$ by the element $g$ of the recovered group,
and take the corresponding balanced words $(g,0,-g),(0,g,-g)$
by incidence. The sign test of Lemma~\ref{tri}, with the separate
characteristic-two clause, translates membership in $H_b$.
Thus the parameters can be existentially quantified in every
translation, with no named constants in the original structures.

For the reverse reductions apply Lemma~\ref{coding}. A sentence
on two disjoint sorts reduces effectively to a Boolean combination
of sentences in each sort. Inductively place the formula under a
quantifier in disjunctive normal form and move the other sort's
conjuncts outside each existential quantifier. Negation handles
universal quantifiers. This proves both the Turing assertions and
the equivalences for elementary theories. Julia Robinson's
definition of the integers in the rational field
\cite[Theorem~3.1 and \S4]{jr} gives undecidability of its complete
theory, hence of each indicated fragment over $\mathbb Q$.
This proves Theorem~\ref{C}.
\end{proof}

\section{A field without a grading}\label{pencils}
We now dispense with all neighbouring words. The new source of labels is the formal determinant of a pencil with different block sizes. The relation between three-tensors and matrix pencils is classical, including in entanglement classification \cite{pencil}. Cross-ratios have long been used in recognition of projective transformations \cite{staudt}. Our task is to recover the arithmetic from a structure in which neither a pencil nor a projective point is named.

Suppose that $G$ is trivial. For a fixed pair of sites write $M_j$ for the class of a matrix of rank $j$ on them with a vector at the remaining site. The chain argument of Lemma~\ref{pair} works without neighbours. Choose a rank-two class and recognize $M_j$ for $2\le j\le15$ by requiring a chain of exactly $j$ nonzero predecessors including itself, containing the chosen class. The three choices give the same construction after permuting sites. Put $M_1$ equal to the unique atom.

\begin{lem}[A labelled line]\label{pmark}
Let $J\subseteq\{1,2,3,4,5\}$ have at least three elements and set
\[
 n_J=\sum_{j\in J}j,\qquad T_J=\bigoplus_{j\in J}M_j.
\]
The covers of $M_{n_J}$ below $T_J$ which do not lie below any sum obtained by replacing two summands $M_i,M_j$ by $M_{i+j}$ are in bijection with ordered configurations of $|J|$ distinct points of $\mathbb P^1(K)$ omitting at least one rational point, modulo projectivities. The labels are the indices in $J$. For $i\in J$ and $|J|\ge4$, deletion of $i$ is the unique configuration $z$ for $J\setminus\{i\}$ satisfying
\[
                  x\ord z\oplus M_i.
\]
\end{lem}
\begin{proof}
Use reduced spaces and set $n=n_J$. Between the two bounds both matrix sites have dimension exactly $n$. Thus the two maps from $T_J$ at those sites are invertible, and in suitable bases every intermediate tensor has the form
\[
           \sum_{j\in J} v_j\otimes I_j
\]
on separate square blocks of sizes $j$, with $I_j$ the identity matrix tensor. The $v_j$ span the first space $U$. Restriction to $M_n$ is possible exactly when some $\lambda\in U^*$ is nonzero on every $v_j$, by contraction and invertibility of the matrix sites. In particular no $v_j$ is zero. A cover must have $\dim U=2$. Indeed dimension one gives $M_n$, and in higher dimension one can project by $\lambda$ and an independent functional. This yields a strict intermediate tensor of first dimension two, since the $v_j$ span $U$. Conversely all strict restrictions in the interval decrease the first dimension, proving the cover assertion.

For $\dim U=2$ the determinant of the contraction with a variable functional $Z$ is
\[
                \prod_{j\in J} Z(v_j)^j .
\]
This is a polynomial identity, including over a finite field. A change of the matrix bases multiplies it by a nonzero constant. The first basis acts by a projectivity. A repeated point allows two blocks to merge after an invertible rescaling. Conversely a restriction from a merged sum has at most $|J|-1$ distinct linear factors by the same determinant calculation, as the matrix maps are still invertible. Thus precisely the distinct configurations survive. Unique factorization labels the points by their different multiplicities. Projectively equal configurations give equivalent tensors by separately rescaling the blocks. A functional avoiding every vector exists exactly when the points omit a point of the projective line.

Actual deletion satisfies the displayed comparison. In any such comparison, the coefficient space of $z$ maps with rank two, since a rank drop would identify at least two points or give zero determinant. Its image therefore gives the same projective configuration on those indices. The multiplicities force each label, proving uniqueness. All sums stay within the bound fifteen.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{D}]
For fields of size two, three or four, the largest nonempty configuration size in the preceding test is respectively less than three, three or four. This identifies the field by the uniqueness of finite fields of each size. One may translate field sentences on these branches directly by their finite tables. In the remaining case $|K|\ge5$, every configuration of at most five distinct points omits a point. Normalize the first three labels to $\infty,0,1$. A projectivity with these prescribed images exists by sending two independent representatives to coordinate lines and scaling their ratio using the third point. It is unique since a diagonal projectivity fixing the third line is scalar.

A four-label class in increasing order thus represents an element of $X=K\setminus\{0,1\}$. A five-label class represents $(\infty,0,1,x,y)$ with $x,y\in X$, $x\ne y$. The four deletions of labels $5,4,3,2$, in this order, have normalized coordinates
\[
                 x,\quad y,\quad h=y/x,\quad t=(y-1)/(x-1).
\]
These follow by normalizing the surviving triples. The four coordinate sets initially come with no identifications. The first two are identified by the unique missing partner in the five-label relation, since only $x=y$ is excluded. For a fixed third coordinate the possible second coordinates are $X\setminus\{h\}$, by letting $x$ vary and excluding output one. Thus the missing partner identifies this coordinate with $h$. For fixed fourth coordinate the outputs $1+t(x-1)$ in $X$ omit exactly $1-t$, so identify the fourth coordinate with $z=1-t$. Each identification is a definable bijection.

Adjoin two formal elements $0,1$ (one can use the zero class and the atom). The relation on $x,h,y$ gives $y=xh$ for $x,h\in X$, filling a missing output with $1$. The relation on $x,z,y$ gives
\[
                 y=x+(1-x)z,
\]
filling a missing output with $0$. Indeed for $x,z\in X$ the latter expression is never $1$ or $x$. Extend multiplication in the prescribed way at $0,1$. For $x\in X$, the unique $z$ giving zero in the second table belongs to $X$ and equals $-x/(1-x)$. The scalar $-1$ is the unique nonidentity square root of one if it exists, and one otherwise. Hence the tables give $1-x=-x/z$ and give the complement also at zero and one by exchange. For $a\ne0$ recover $a+b=a(1-(-b/a))$ and use $0+b=b$. This proves recovery of the field, without choosing scalar values in the original fragment.

Every test used above has bounded length and is first-order, with the initial choice of pair quantified as in Section~\ref{logic}. The reverse coding is Lemma~\ref{coding} with one degree. The trivial grading is distinguished from all others by having a single atom. Its crossing is uniquely trivial. Thus the field isomorphism, symmetric classification and theory statements extend as asserted. This proves Theorem~\ref{D}.
\end{proof}

\section{Scope and open questions}
For a fixed nontrivial finite grading group the additive theory
has exactly the Turing degree of the field theory. For instance
the ten-summand fragment with binary grading already interprets
rational arithmetic. The numerical bound concerns local descriptions
of each class. Even a single recovered plane has infinitely many
points over an infinite field.

The proofs use exact order and the supplied partial sum. Does the
order alone suffice? What is the least universal bound in the
three-site problem? Can the five pencil labels be encoded by fewer than fifteen summands? Reconstruction from spectral inequalities alone and the
classification of individual automorphisms of the ordered semiring
also remain separate questions.

\section{The unit, the trace quotient and extensions}
A nonsplit inclusion of the unit into a representation supplies an
invariant vector. No invariant linear functional takes that vector to
one. Consequently, exact restriction can tell the vector from both the
zero vector and the identity state. This simple observation suggests
two questions. Can the restriction order identify what is lost under
the trace quotient? Which extension data can be read before passing to
that quotient?

The questions concern the operations of tensor restriction and direct
sum used in Strassen's theory \cite{str} and their categorical form in
\cite{prev}. For graded spaces the degree labels can be recovered by
three-site comparisons Theorems~\ref{A} and~\ref{D}. In a mixed category
the minimal nonzero states need not play the role of the homogeneous
simple tensors. We give a way of finding the graded model inside the
mixed order. This also separates the problem of recovering that model
from the study of extension classes.

\subsection{Conventions}
Fix a field $K$ and an essentially small additive rigid symmetric
$K$-linear tensor category $\cC$ with bilinear tensor product and
$\End(\one)=K$ for its unit $\one$. For $r\ge1$, a state has local
objects $X_1,\ldots,X_r$ and a morphism
\[
                   t:\one\longrightarrow\bigotimes_{i=1}^r X_i.
\]
Write $x\ord y$ if a product of local morphisms takes a representative
of $y$ to one of $x$. Identify mutually obtainable states. Local maps
compose, so the comparison holds for any chosen representatives.
The zero morphisms give one class $0$. The direct sum $\oplus$ places
two states in the two diagonal blocks of the local biproducts. The
product $\bp$ tensors states and regroups the factors by site using
the symmetry. Its identity $1$ uses $\one$ at every site and the
canonical unit identification. Block sums and tensor products of
local maps preserve restriction. The distributivity isomorphisms and
symmetry therefore give a commutative ordered semiring $\Sp_r(\cC)$.

Write $\Neg$ for the ideal of negligible morphisms in the sense of
Barrett and Westbury, as recalled in \cite[Definition~2.1]{eo}.
A map $a:X\to Y$ belongs to $\Neg$ if $\tr(ba)=0$ for every
$b:Y\to X$, with the symmetric categorical trace. Write
$\cC/\Neg$ for the category with the same objects and morphisms
modulo this ideal. We require no semisimplicity theorem for that category.

\subsection{Main results}
The first construction uses only the ordered semiring. It allows
arbitrary test states, even when the original state has a short description.

\begin{introtheorem}[Trace quotient]\label{uA}
In $R=\Sp_r(\cC)$ define
\[
 \II=\{n\in R:\ \nexists z\in R\text{ with }1\ord n\bp z\},
 \quad x\sqsubseteq y\ \Longleftrightarrow\
             \exists n\in\II\quad x\ord y\oplus n.
\]
Then $\II$ is the kernel over zero of the natural map
$R\to\Sp_r(\cC/\Neg)$. The relation $\sqsubseteq$ is the pullback
of the target order. For mutual comparison $\sim$ in this relation,
\[
                     R/{\sim}\ \cong\ \Sp_r(\cC/\Neg)
\]
as ordered semirings, with quotient order induced by $\sqsubseteq$.
\prooflink{utrace}
\end{introtheorem}

For the next results let $\cC$ be neutral Tannakian over $K$. Thus
$\cC$ is abelian with a faithful exact $K$-linear symmetric tensor
functor $\omega$ to finite-dimensional $K$-spaces. Write
$P=\Pic(\cC)$ for the group of isomorphism classes of invertible
objects, called lines, and $\cC_{\pt}$ for the full subcategory of
finite direct sums of lines. Let $\UU$ denote the multiplicative units
of $R$. Write $D_h$ for the classes below a sum of at most $h$ members
of $\UU$, allowing repetitions and the empty sum. We give $D_h$ the
order, constants $0,1$ and graphs of both operations whenever the
inputs and output belong to $D_h$, for $h\ge1$.

\begin{introtheorem}[Bounded extraction]\label{uB}
For every $r,h\ge1$ the pointed fragment
\[
                  D_h\cap\Sp_r(\cC_{\pt})
\]
is a parameter-free definable substructure of $D_{3h}$, taking the
operation graphs on the indicated domain. On $D=\bigcup_{h\ge1}D_h$
there is a canonical order-preserving semiring retraction
$v:D\to\Sp_r(\cC_{\pt})$. For $x\in D_h$, the class $v(x)$ is the
least $y\in D_h$ satisfying
\[
       \exists n\in D_{2h}\quad x\ord y\oplus n
                   \quad\text{and}\quad
                    (\forall u\in\UU)\ u\not\ord n.
\]
\prooflink{ubounded}
\end{introtheorem}

In particular, the field and the Picard group can be read without
specifying a fibre functor in the input. The following implication
uses Theorem~\ref{A} or Theorem~\ref{D}.

\begin{introcorollary}[Three sites]\label{uC}
For neutral Tannakian categories over fields $K,K'$ with Picard
groups $P,P'$, an isomorphism of their three-site fragments gives
\[
                  D_{45}\cong D'_{45}
                  \quad\Longrightarrow\quad
                  K\cong K',\qquad P\cong P'.
\]
For nontrivial Picard groups $30$ suffices. The same implication
holds for the full ordered semirings.
\prooflink{ubounded}
\end{introcorollary}

The interval below $1$ offers a second source of information. Use
Yoneda extensions and set $F(B)=\Ext^1_{\cC}(B,\one)$, contravariant
by pullback. Let $\mathcal L(F)$ be the inclusion poset of additive
subfunctors generated by finitely many elements in possibly different
$F(B)$. Generation means closing under sums and pullback along all maps.

\begin{introtheorem}[The unit interval]\label{uD}
For every neutral Tannakian category and every $r\ge1$ there are
an order isomorphism and a semisimplicity criterion
\[
 (0,1]_{\Sp_r(\cC)}\cong\bigl(\mathcal L(F)^{\op}\bigr)^r,
 \qquad
 [0,1]=\{0,1\}\quad\Longleftrightarrow\quad
 \cC\text{ is semisimple}.
\]
Every class strictly between $0$ and $1$ is negligible and has
nonzero tensor powers of every positive order.\prooflink{uinterval}
\end{introtheorem}

The theorem describes the unmarked interval as a poset. Identifying
a particular coefficient object within that description requires
additional information. Section~\ref{uapplication} works out the
result with a specified coefficient and compares two examples
from the arithmetic tensor curve literature \cite[\S1]{mixed}.

The arithmetic application concerns the least higher Chow degree
of a rational realization of an extension, in the sense of
\cite{chow}. Two-way realization uses a single cycle and coefficient
maps in both directions. Section~\ref{umeets} specifies these maps
and explains why combining classes by a direct sum gives a meet.

\begin{introtheorem}[Simultaneous degrees]\label{uE}
Assume the degree theorems and motivic inputs of \cite{chow}.
For every $n\ge2$ and $M>0$ there are $n$ incomparable extension
states over $\Q(\sqrt2)$ generating a meet structure of nonempty
subsets ordered by reverse inclusion. Every nonempty sublist has
the same least one-way degree. All proper nonempty sublists have
the same least two-way degree, exceeding that of the whole list
by more than $M$.
\prooflink{umeets}
\end{introtheorem}

Over a discrete valuation ring, Theorem~\ref{ulevels} recovers the
tower of trace levels from one marked scalar. Theorem~\ref{ucompare}
specifies exactly what extra data on a rational comparison identify
the integral morphism lattices modulo the trace radical. Theorem~\ref{uloss} gives a sharp error bound under a change of these lattices.

\section{Strategy for trace tests and extension data}
Duality turns an unrestricted scalar test into a product of local
evaluations. On sums of units one can replace this unbounded test by
a search for a single unit below the state. The third argument follows
a different route, through the quotient of an inclusion of $\one$.

\begin{center}
\begin{tikzpicture}[>=Stealth,n/.style={draw,rounded corners,align=center,font=\small,inner sep=4pt,text width=37mm},m/.style={n,thick,fill=black!6},e/.style={n,dashed,draw=citeblue}]
\node[n] (a) at (-4.65,0) {Dual tests\\Lemma~\ref{udual}};
\node[m] (b) at (-4.65,-1.7) {Trace quotient\\Theorem~\ref{uA}};
\node[n] (c) at (0,0) {Units\\Lemma~\ref{uunits}};
\node[n] (d) at (0,-1.7) {Line projections\\Lemma~\ref{uproj}};
\node[m] (f) at (0,-3.4) {Bounded extraction\\Theorem~\ref{uB}};
\node[n] (g) at (-4.65,-3.4) {Graded theorem\\Theorems~\ref{A} and~\ref{D}};
\node[m] (h) at (0,-5.1) {Three sites\\Corollary~\ref{uC}};
\node[n] (i) at (4.65,0) {Pullback criterion\\Lemma~\ref{upull}};
\node[m] (j) at (4.65,-1.7) {Unit interval\\Theorem~\ref{uD}};
\node[n] (k) at (4.65,-3.4) {Fixed coefficients\\Proposition~\ref{ufixed}};
\node[n] (l) at (4.65,-5.1) {Kummer comparison\\Example~\ref{ukummer}};

\node[m] (q) at (-4.65,-5.1) {Trace levels\\Theorem~\ref{ulevels}};
\draw[->] (b.west) -- ++(-0.4,0) |- (q.west);
\foreach \s/\t in {a/b,c/d,d/f,b/f,f/h,g/h,i/j,j/k,k/l}{\draw[->](\s)--(\t);}
\node[m] (mn) at (4.65,-6.8) {Meets and depths\\Lemma~\ref{uleast}};
\node[m] (bdeg) at (4.65,-8.5) {Joint degrees\\Theorem~\ref{uE}};
\node[e] (odeg) at (0,-8.5) {Chow degrees\\\cite{chow}};
\node[m] (int) at (-4.65,-6.8) {Integral data\\Theorem~\ref{ucompare}};
\node[m] (loss) at (-4.65,-8.5) {Sharp loss\\Theorem~\ref{uloss}};
\draw[->] (j.east) -- ++(0.36,0) |- (mn.east);
\draw[->] (mn)--(bdeg); \draw[->] (odeg)--(bdeg);
\draw[->] (int)--(loss);
\end{tikzpicture}
\end{center}
Heavy boxes mark main results and dashed boxes mark the external
inputs. The Kummer calculation uses the rows in
\cite[\S1]{mixed}. Theorem~\ref{uE} uses the
interval, the support calculation and the two external degree theorems.
Theorem~\ref{ucompare} uses rigidity and lattice duality. The mixed transfer makes the separate
assumption that a specified tensor equivalence exists.

\section{The trace quotient from local comparisons}\label{utrace}
We record why the trace ideal works in this generality. Cyclicity
of trace follows by moving a morphism through evaluation using its
dual and then back through coevaluation. It implies that compositions
on either side of a negligible map remain negligible. For a test
$b:Y\otimes Z\to X\otimes Z$, closing the $Z$-factor by coevaluation
and evaluation gives a partial trace $b_Z:Y\to X$ and
\[
                 \tr\bigl(b(a\otimes\mathrm{id}_Z)\bigr)
                        =\tr(b_Z a).
\]
Indeed the evaluation for the dual of a product first contracts the
inner dual pair and then the outer pair, and the symmetry puts the
$Z$-pair inside. This proves stability under tensoring with identities,
hence with arbitrary maps by composition. Linearity gives an additive
tensor ideal. In particular the quotient carries the required operations.

\begin{lem}\label{udual}
A state $t$ represents a class in $\II$ exactly when $t\in\Neg$.
\end{lem}
\begin{proof}
Put $X=\bigotimes_i X_i$. The trace on $\End(\one)$ is the identity.
Consequently $t$ is negligible exactly when $\lambda t=0$ for all
$\lambda:X\to\one$. A witness $1\ord t\bp z$ gives such a functional
with value one by inserting $z$ and applying the local maps. Conversely
if $\lambda t\ne0$, rescale $\lambda$ to have value one. Under rigidity
and the symmetry, $\lambda$ corresponds to a state $z$ on the
$X_i^\vee$. Applying the local evaluations to $t\bp z$ gives
$\lambda t$ by the duality identities. This is a witness.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{uA}]
Every state in the quotient has a representative upstairs. A state
is equivalent to zero precisely when its morphism is zero, since no
local maps can turn the zero morphism into a nonzero one. This proves
the kernel assertion by Lemma~\ref{udual}.

Suppose the image of $x$ restricts from the image of $y$. Lift the
local maps to $f_i:Y_i\to X_i$, and choose representatives $t,s$
of $x,y$. The difference
\[
                d=t-\bigl(\bigotimes_i f_i\bigr)s
\]
is negligible. The local maps $[f_i,\mathrm{id}_{X_i}]$ on
$Y_i\oplus X_i$ carry the block sum of $s$ and $d$ to $t$. Thus
$x\sqsubseteq y$. Conversely a witness for $x\sqsubseteq y$ maps
to a comparison with the sum of the image of $y$ and a zero state.
The latter summand can be removed or added by projections and
inclusions. The map respects both operations, so taking mutual
comparison proves the claimed ordered isomorphism.
\end{proof}

\section{Extracting the pointed category}\label{ubounded}
From now on assume neutrality. Exactness and faithfulness allow
images and zero morphisms to be checked after applying $\omega$.
The unit is simple, as its fibre has dimension one. An object is
a line exactly when its fibre has dimension one. Indeed the
evaluation of such an object is an isomorphism on fibres and
therefore an isomorphism. The converse follows by multiplying
dimensions. Lines are simple, with endomorphism field $K$ by
tensoring with the inverse.

\begin{lem}\label{uunits}
The units of $\Sp_r(\cC)$ are precisely the nonzero states on lines
$L_i$ such that $\bigotimes_i L_i\simeq\one$, up to mutual restriction.
\end{lem}
\begin{proof}
Such states have inverses on the dual lines by evaluation and rescaling.
Conversely take states $t,s$ representing inverse classes. For each
site, contracting the other factors gives a morphism to the local
object from the dual of the product of those other factors. Its fibre
rank cannot increase under restriction. On a product of states the
contraction, up to permutations, is the tensor product of the two
contractions. Since the rank for $1$ is one, all these ranks for $t$
and $s$ are one. Write $i_j:L_j\to X_j$ and $k_j:M_j\to Y_j$ for the
inclusions of the image lines at site $j$.

The tensor $t$ factors through $\bigotimes_j i_j$. On fibres it lies
in each subspace obtained by imposing the image condition at a single
site. Choosing complements as vector spaces shows their intersection
is the tensor product of the images. Composing with the categorical
cokernel now gives zero by faithfulness. The factorization of $s$ is
identical. Both factorizations from $\one$ to products of lines are
isomorphisms. Finally $1\ord t\bp s$ gives maps
$b_j:X_j\otimes Y_j\to\one$ with $b_j(i_j\otimes k_j)\ne0$ at
each site. The adjoint $X_j\to M_j^\vee$ of the restriction along
$k_j$ is an isomorphism on $L_j$. Composing with its inverse there
splits $i_j$. Thus $t$ restricts back to its state on the image lines.
\end{proof}

By fullness, the pointed states have exactly their original order
inside the ambient semiring. They all lie in $D$, since expansion
in line summands expresses a state as a finite sum of images of
units. Here and below the sum of morphisms into fixed local objects
is obtained from the block sum by local fold maps.

\begin{lem}\label{uproj}
For $x\in D_h$ split each local object as $X_i=A_i\oplus B_i$, where
$A_i$ is a sum of lines and $B_i$ has no line summand. Project a
representative $t$ onto the $A_i$ to obtain $p$. Then $[p]\ord x$,
and $t$ differs from the inclusion of $p$ by a negligible state
whose class belongs to $D_{2h}$. Moreover
\[
        x\in\II\quad\Longleftrightarrow\quad p=0
                \quad\Longleftrightarrow\quad
                       \nexists u\in\UU\text{ with }u\ord x .
\]
\end{lem}
\begin{proof}
Each split removes one fibre dimension, so the decompositions exist.
Projection realizes the stated restriction. By Lemma~\ref{uunits},
$t$ is a sum of at most $h$ images of unit states. Expand each
local map from its line into its components in $A_i$ and $B_i$.
After subtracting the inclusion of $p$, each remaining term contains
at least one map $a:L\to B_i$.

To test this term by an arbitrary functional on the product, insert
all the maps at the other sites, retaining their source lines.
Their tensor product of sources is a line $M$, with
$L\otimes M\simeq\one$. The functional so restricted gives a map
$B_i\to M^\vee$. If its composite with $a$ were nonzero it would be
an isomorphism $L\to M^\vee$, splitting a line from $B_i$. This is
impossible. The argument allows every other component to land in
a complementary summand as well. The difference is therefore
negligible by linearity. Its bound follows directly from expressing it
as $t$ plus the negative of the included projection, each using at
most $h$ units. Negation is implemented by a scalar at one site.

If $p\ne0$, a nonzero coordinate in its line decomposition restricts
to a unit. Every unit admits a product test with its inverse, hence
so does $x$. If $p=0$, the difference is $t$ itself, giving $x\in\II$.
This proves all equivalences.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{uB}]
The map in Theorem~\ref{uA} is fully order-reflecting on pointed
states. Indeed a map between sums of lines is a matrix of scalars
between isomorphic lines. Any nonzero entry can be paired with the
reverse matrix unit to give that scalar as trace, because each line
has trace dimension one. Thus the quotient changes none of these
morphism spaces or their state comparisons.

By Lemma~\ref{uproj} the image of every $x\in D$ equals the image of
a pointed state $[p]$. This determines $[p]$ uniquely as a class,
independent of the splittings. Since sums and products of pointed
states are pointed, and $D_h\oplus D_k\subset D_{h+k}$,
$D_h\bp D_k\subset D_{hk}$, it defines an order-preserving
semiring retraction $v$. In particular $v(y)\ord y$ on $D$.

For fixed $x\in D_h$ the difference in Lemma~\ref{uproj} witnesses
the displayed test of Theorem~\ref{uB} with $y=v(x)$, using the
inclusions and fold maps. Any other witness gives
$v(x)\ord v(y)\ord y$, because $v(n)=0$. This proves leastness.
All units and their inverses belong to $D_1$, so the formula
$\exists w\ (u\bp w=1)$ recognizes them in $D_{3h}$. The sets
$D_h,D_{2h}$ are definable there by successively forming sums of
units and testing the order. The sum $y\oplus n$ lies in $D_{3h}$.
The test and leastness are consequently first-order formulas for
fixed $h$. The fixed points $x=v(x)$ in $D_h$ are exactly the
claimed fragment.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{uC}]
Choose one line $L_g$ and a nonzero fibre vector for each $g\in P$,
using the identity at $g=0$. The isomorphism
$L_g\otimes L_k\to L_{g+k}$ taking the chosen tensor of vectors to
the chosen vector is unique, since any isomorphism can be rescaled.
Coherence and symmetry hold on the vectors and hence by faithfulness.
Matrices of maps between sums of lines now identify $\cC_{\pt}$ with
finite-dimensional $P$-graded spaces with ordinary symmetry. A unit
is a simple state on degrees summing to zero, and every such state
is a unit. Fullness identifies the recovered fragment at $h=15$ with
the graded structure with its order and partial sum. Apply
Theorems~\ref{A} and~\ref{D}. At $h=10$ Theorem~\ref{A} suffices
if the Picard groups are nontrivial. The trivial group is recognized
by the unique unit at three sites. In the full semiring the relevant
bounded domains are definable by the same sum tests.
\end{proof}

\section{Extensions in the interval below one}\label{uinterval}
An inclusion $i:\one\to E$ determines an extension with quotient
$B=\operatorname{coker}(i)$. Write $z\in F(B)$ for its class.
For any $T$ the image of
\[
              \ch(T,B)\longrightarrow F(T),\qquad a\longmapsto a^*z
\]
is the value at $T$ of the subfunctor $\langle z\rangle$ generated
by $z$. Indeed the map is additive, natural in $T$, and takes the
identity to $z$. We use the usual pullback and Baer sum description
of extensions, as in \cite[\S12.6]{stacks}.

\begin{lem}\label{upull}
Let $i_z:\one\to E_z$ and $i_w:\one\to E_w$ represent extensions
with quotients $B$ and $T$. The following conditions are equivalent.
\begin{enumerate}
\item There is a map $a:E_w\to E_z$ with $a i_w=i_z$.
\item There is a map $f:T\to B$ with $w=f^*z$.
\item $\langle w\rangle\subseteq\langle z\rangle$.
\end{enumerate}
\end{lem}
\begin{proof}
The map $a$ induces $f$ on cokernels. Its map from $E_w$ to
$T\times_B E_z$ induces the identity on both ends of the short
exact sequences, hence is an isomorphism by exactness. Conversely,
an equivalence with that pullback followed by the projection gives
$a$. The last condition is equivalent to membership of $w$ in the
image at $T$, by the description above.
\end{proof}

A finite list $z_j\in F(B_j)$ gives one class $z$ on $\bigoplus_j B_j$
whose components are $z_j$. In detail, sum the pullbacks along
the projections. Pullback along each inclusion recovers its component,
and additivity applied to the decomposition of the identity shows
uniqueness. This proves
$\langle z\rangle=\sum_j\langle z_j\rangle$, including the zero
subfunctor via the split extension.

\begin{proof}[Proof of Theorem~\ref{uD}]
Every nonzero state below $1$ is a product of nonzero local maps
$i_j:\one\to E_j$. They are monic by simplicity. A restriction to
another such tensor of maps $i'_j$ induces, at each site, a map
carrying $i_j$ to a nonzero scalar multiple of $i'_j$. Indeed equality
of nonzero decomposable tensors on fibres forces equality of the
individual spans by contraction in all other positions. The scalars
belong to $K$, and their product is one. Rescaling the local maps
therefore gives exact equality at each site. Conversely exact
equalities give the desired restriction. Lemma~\ref{upull} identifies
this order site by site with reverse inclusion of generated
subfunctors. The finite-list construction proves surjectivity and
mutual comparison is equality of the corresponding tuples.

The interval collapses to its two endpoints exactly when $F=0$.
In that case every map $A\to\one$ extends along any monomorphism
$A\to B$. Push out the monomorphism along the map and split the
resulting inclusion of $\one$, whose cokernel is $B/A$. Hence $\one$
is injective. For any $Y$ we have
\[
       \ch(-,Y)\simeq\ch(-\otimes Y^\vee,\one).
\]
Tensoring is exact, as may be checked on fibres, so every $Y$ is
injective. Every short exact sequence splits. The converse follows
because in a semisimple category all extensions split.

Finally a class strictly below $1$ has at least one nonsplit
inclusion. If a functional on the product paired nontrivially with
the state, insertion of the other local maps would give a nonzero
scalar on that inclusion, hence a retraction after scaling.
Thus the state is negligible. Every positive tensor power remains
nonzero on fibres, proving the last assertion.
\end{proof}

\section{Coefficient objects and the arithmetic tensor curve}\label{uapplication}
A choice of coefficient object gives a tractable part of the poset.
For $B\in\cC$, put $H=\End(B)$, with multiplication by composition,
and give $F(B)$ the right action $z\cdot f=f^*z$. For a tuple
$z=(z_1,\ldots,z_d)$ in $F(B)^d$ write $x_z$ for the state given
by its extension inclusion at the first site and identities elsewhere.
Its extension quotient is $B^{\oplus d}$.

\begin{prop}\label{ufixed}
For tuples of arbitrary finite lengths the comparison is
\[
            x_z\ord x_w
            \quad\Longleftrightarrow\quad
            \sum_j w_jH\ \subseteq\ \sum_i z_iH.
\]
Thus these classes give the reverse inclusion poset of finitely
generated right $H$-submodules of $F(B)$. When $H=K$ the classes
from individual nonzero vectors form a projective antichain.
\end{prop}
\begin{proof}
The restriction is equivalent to a pointed map on the first site,
since any scalar introduced at the other sites can be absorbed there.
By Lemma~\ref{upull} it requires a map from the quotient for $w$ to
the quotient for $z$. Its matrix $(f_{ij})$ must satisfy
$w_j=\sum_i z_i\cdot f_{ij}$ for all $j$, by additivity of pullback.
Columns can be prescribed independently. These equations are exactly
the stated inclusion, and each finite list of generators gives a tuple.
Distinct one-dimensional subspaces are incomparable.
\end{proof}

\begin{ex}[Two Kummer rows]\label{ukummer}
The opening example of \cite[\S1]{mixed} compares $(15,1)$ and
$(3,5)$ over $\Q$. Here is its interpretation using exact restriction.
Fix a prime $\ell$ and work in continuous finite-dimensional
$\Q_\ell$-representations of the absolute Galois group of $\Q$.
Write $T=\Q_\ell(1)$ for the cyclotomic line. Tensor the extension
of two trivial lines by $T$ in that example with $T^\vee$, so
$B=T^\vee$ and $H=\Q_\ell$. Let $a,b\in F(B)$ be the twisted
Kummer classes of $3,5$. They are independent. Indeed Kummer
cocycles arise by choosing compatible $\ell$-power roots and taking
their Galois ratios. Products give sums. If an integral
$\ell$-adic linear combination were zero rationally, multiplying
by a fixed power of $\ell$ would make its cocycle an integral
coboundary, by clearing the denominator of a cobounding vector.
Reducing modulo $\ell^m$ would then give a trivial Kummer class
for $3^{u_m}5^{v_m}$, where $u_m,v_m$ represent the two scaled
coefficients modulo $\ell^m$. A coboundary means that the chosen
root can be multiplied by a root of unity to become rational.
Its valuations at $3,5$ force $\ell^m$ to divide both exponents.
Letting $m$ vary gives zero coefficients. Clearing denominators
also covers arbitrary rational $\ell$-adic coefficients.

The two tuples are $(a+b,0)$ and $(a,b)$. Proposition~\ref{ufixed}
therefore gives the strict comparison
\[
                     0<x_{(a,b)}<x_{(a+b,0)}<1.
\]
Each individual valuation coordinate gives equal spans for the
two rows. At $3$ both rows become $(1,0)$, at $5$ they become
$(1,0)$ and $(0,1)$, and elsewhere both vanish. This calculation
concerns the valuation coordinates alone. Both global states go
to zero under the trace quotient. Neither the strict comparison
nor the independence proof requires an analytic order formula.
\end{ex}

\subsection{Scope of the comparison}
An exact symmetric tensor equivalence transports all states,
restriction witnesses and dual tests. A quasi-inverse reflects
comparisons. Exactness identifies the pointed short exact sequences
and their pullbacks, so the identification also respects the
coefficient description when the coefficient is transported.
Consequently, assuming the mixed reciprocity equivalences of
\cite[Theorem~1.2]{mixed}, these conclusions apply between the
Tannakian scalar extension to $\C$ of the geometric Galois category
and the corresponding category of logarithmic connections, for each
number field and the choices specified there. This transfer concerns
the two categories over $\C$. It supplies no preferred comparison,
integral lattice or mixed Hodge filtration. The calculation above
took place directly over $\Q_\ell$ and does not rely on the transfer.

\section{Integral comparisons at every trace level}\label{utower}
The trace argument has a version over a discrete valuation ring
$O$ with uniformizer $\pi$. Let $\cD$ be an additive rigid symmetric
$O$-linear tensor category with $\End(\one)=O$. Define the state
semiring by the same local maps as before. Mark the scalar state
$q$ given by $\pi$ on the tensor of $r$ units. For $m\ge1$ let
$\mathcal N_m(X,Y)$ consist of maps $a:X\to Y$ for which
$\tr(ba)\in\pi^mO$ for all $b:Y\to X$. The partial trace argument
of Section~\ref{utrace} gives a tensor ideal. Use $\mathcal N_\infty$
for the maps satisfying the zero trace test. Set
\[
 I_m=\{n:\ \nexists z\quad q^{m-1}\ord n\bp z\},
 \qquad
 x\ord_m y\quad\Longleftrightarrow\quad
 \exists n\in I_m\quad x\ord y\oplus n.
\]
The power uses the semiring product and $q^0=1$.

\begin{thm}[Trace levels and exact lifting]\label{ulevels}
The marked ordered semiring determines the ordered semirings
$\Sp_r(\cD/\mathcal N_m)$ and the comparison maps from larger
to smaller levels. The pullback of restriction at level $m$ is
$\ord_m$. If $O$ is complete with finite residue field and all
morphism modules are finite over $O$, then
\[
  (\forall m\ge1\ \ x\ord_m y)
  \quad\Longleftrightarrow\quad
  x\text{ restricts from }y\text{ in }\cD/\mathcal N_\infty.
\]
In particular, if the tests on states separate nonzero states,
every failure of exact restriction is detected at a finite level.
\end{thm}
\begin{proof}
For a state $t:\one\to X$ the possible values $\lambda t$ with
$\lambda:X\to\one$ form an ideal of $O$. As in Lemma~\ref{udual},
the criterion $q^{m-1}\ord t\bp z$ for some $z$ is precisely that
this ideal contain $\pi^{m-1}$. A value of smaller valuation can
be scaled to that element. Its absence is exactly membership of
$t$ in $\mathcal N_m$. Lifting the maps and taking the difference
as in Theorem~\ref{uA} proves the order assertion. Mutual comparison
thus gives each quotient and the identity on representatives gives
all the transition maps, since the ideals are nested.

Fix representatives of $x,y$. In the product of the modules of
possible local maps from the carriers of $y$ to those of $x$, take
the set where the output differs from the prescribed state by a
member of $\mathcal N_m$. This set is closed. Indeed compositions
and tensor products are continuous by multilinearity in finite
modules, and the test is an intersection of inverse images of the
closed ideal $\pi^mO$. The product is compact since finite modules
are quotients of finite powers of the compact ring $O$. The sets
are nested. Nonemptiness at every level therefore gives a single
tuple satisfying all tests, with residual difference in
$\mathcal N_\infty$ since $\bigcap_m\pi^mO=0$. The converse follows
by projection. If nonzero states are separated, the residual
difference itself is zero.
\end{proof}

For instance, take a finite group and all finite free
$\Z_p$-lattices with its action. A nonzero invariant vector admits
a nonzero pairing by averaging a rational linear form and clearing
denominators. Thus the last assertion applies even when $p$ divides
the group order. In the regular representation of a group of order
$p^a$, the sum of the basis vectors first survives at trace level
$a+1$, since all invariant forms evaluate in exactly $p^a\Z_p$.
That vector already survives ordinary reduction modulo $p$. The
two filtrations measure different properties.

This theorem reconstructs the quotient comparisons of the given
maps. It neither lifts arbitrary modular morphisms nor tests
whether the category supplied contains all algebraic cycles.
For categories over a noncomplete localization the compactness
step concerns the completed morphism modules and gives no descent
assertion on its own.

\section{Supports, meets and two Chow degrees}\label{umeets}
We now retain the coefficient objects. First take a neutral Tannakian
category with an exact finite weight filtration, strict for maps, with
$\one$ pure of weight zero. Put $E(V)=\Ext^1(\one,V)$ and take
coefficients of strictly negative weights. For $e$ with middle term
$P_e$, let $s(e)$ use the inclusion $\one\to P_e^\vee$ dual to the
quotient, with unit states elsewhere. Thus $s(0)=1$. Write $d(V)$
for minus the least weight of $V\ne0$, with $d(0)=0$.

\begin{lem}\label{uleast}
Every $e$ lifts uniquely to its least supporting subobject $U_e$.
For $u:V\to W$ between negative objects, $U_{u_*e}=u(U_e)$.
Moreover, for $f\in E(W)$ and for any nonempty finite tuple on
a direct sum,
\[
 s(e)\ord s(f)\ \Longleftrightarrow\
       f=u_*e\text{ for some }u:V\to W,\qquad
 s((e_i)_i)=\bigwedge_i s(e_i).
\]
\end{lem}
\begin{proof}
For $B\subset V$, the term $\ch(\one,V/B)$ vanishes by weights.
The extension sequence identifies $E(B)$ with the kernel of
$E(V)\to E(V/B)$. Two supporting subobjects have supporting
intersection by the injection from the quotient by the intersection
to the sum of the quotients and the same left exactness. Minimal
dimension gives the least support, as in the argument of Deligne
recalled in \cite[\S1]{chow}. If $u_*e$ lifts to $C\subset W$,
then $e$ lifts to $u^{-1}C$, using $V/u^{-1}C\hookrightarrow W/C$.
Taking $C=U_{u_*e}$ gives one inclusion. Pushing the lift of $e$
to its image gives the reverse. Dualizing Lemma~\ref{upull} proves
the comparison. Projections give the lower bound. For any nonzero
common lower bound, use the first-site extension of Theorem~\ref{uD},
dualize, and collect the maps to each $V_i$ in a single map to the
direct sum. All other sites already restrict from the unit. This
proves greatestness even among states with unrestricted coefficients.
\end{proof}

Call an extension reduced if it does not lift to a proper direct
summand of its coefficient. Removing unused summands gives
a reduced pair $(S_e,e_S)$ of the same state by projection
and inclusion. This is the minimum summand construction in
\cite[section on using the same cycles in both directions]{chow}.
Indeed if $a_*e_S=e_S$ then $e_S$ lifts to the stable image
of $a$, since $(a^j)_*e_S=e_S$. For large $j$ the kernel and image
of $a^j$ are complementary by the Fitting decomposition on fibres.
Thus $a$ is invertible. Between two reduced presentations of the
same state, comparison maps in the two directions have invertible
composites, so each is an isomorphism preserving the class. The
uniqueness proof also works without weights.

Set $\delta(s(e))=d(U_e)$ and $\eta(s(e))=d(S_e)$. These depths
are well defined on the indicated states by Lemma~\ref{uleast} and
uniqueness. A lift to $U_e$ gives a state below $s(e)$, with equality
exactly when $U_e\hookrightarrow V$ splits. Indeed a reverse comparison
composed with the inclusion fixes the lifted class on $U_e$ and
is invertible there, giving a retraction. Strictness and projections give
\begin{equation}\label{umeetlaw}
 \delta\left(\bigwedge_i s(e_i)\right)=\max_i\delta(s(e_i)),
 \qquad
 \eta\left(\bigwedge_i s(e_i)\right)\le\max_i\eta(s(e_i)).
\end{equation}
For the equality the support lies in $\bigoplus_i U_{e_i}$ and
projects onto each $U_{e_i}$. For the inequality a reduced summand
can be taken in $\bigoplus_i S_{e_i}$. The first depth reverses
comparisons, a property the second can fail to have.

\subsection{An arithmetic family with a strict drop at a meet}
Here we use the category of simultaneous rational realizations over
a number field in \cite{chow}. The costs refer to a homologically
trivial higher cycle $z$ on a variable smooth variety $Z$, with
Abel--Jacobi extension $a$ by $H^{2b-r-1}(Z)(b)$ for codimension
$b$ and higher degree $r$. One asks for a coefficient map sending
$a$ to $e$. For two-way realization one additionally asks for a map
taking $e$ to that same $a$. The maps are morphisms of realizations.
By the least-degree theorem of \cite{chow} the first minimum is
$\delta-1$ for a nonzero class. By its two-way theorem, the second
is $\eta-1$ when the reduced pair admits the requisite presentation
by Nori motives. In particular it suffices that the reduced
coefficient and extension themselves be realized by a Nori extension.
We use both results as external inputs. For a tuple the reverse
map is from the direct sum, so its component contributions add.
Requiring a reverse map from every single entry separately would
be a different problem.

\begin{proof}[Proof of Theorem~\ref{uE}]
We adapt the three-minima example of \cite{chow} to several distinct
weights. Work over $\Q(\sqrt2)$, write $T_j=\one(j)$ of weight $-2j$,
and take the nonzero Kummer class $\kappa$ by $T_1$ and the nonzero
zeta classes $u_j$ by $T_j$ for odd $j\ge3$ used there. Their Nori
lifts are part of the cited input. Choose distinct odd $r_1,\ldots,r_n
\ge3$ and an odd $L>\max_i r_i+2$. Twist the pair
$(\kappa,u_{L-r_i+1})$ by $r_i-1$ to get
\[
 0\longrightarrow T_{r_i}\oplus T_L
   \longrightarrow B_i\longrightarrow T_{r_i-1}\longrightarrow0.
\]
Let $t_i:T_{r_i}\to B_i$ be the first inclusion. The two choices
at $i$ are $u_{r_i}$ on $T_{r_i}$ and $(t_i)_*u_{r_i}$ on $B_i$.
For $I\subseteq\{1,\ldots,n\}$ use the first at indices in $I$
and the second elsewhere. Denote the tuple by $e_I$.

An endomorphism of $B_i$ acts by scalars on the three different
weight lines. Both attached extensions are nonzero, so the scalars
coincide by functoriality. A map inducing zero on the three lines
factors from the top quotient to the kernel and vanishes by weights.
In particular $\End(B_i)=\Q$. No nonzero map $B_i\to T_{r_i}$
or $B_i\to T_L$ exists, since such a map would split the corresponding
nonzero pushout. For different indices the only possible overlapping
weight of the two blocks is that of $T_L$. Any map then has image
inside this bottom line by strictness, and is zero by the preceding
argument. The same disjointness holds for the other choices across
indices. Every component class is nonzero by left exactness.
Consequently each tuple is reduced, as the only idempotents project
onto subsets of its components. Lemma~\ref{uleast} now gives
\[
 s(e_I)\ord s(e_J)\iff I\supseteq J,\qquad
 s(e_I)\wedge s(e_J)=s(e_{I\cup J}).
\]
Indeed projections select the smaller state at each index and
inclusions or identities recover both original lists. Thus the
equality holds in the ambient order.

Each least support is the sum of the indicated $T_{r_i}$, by the
image formula applied to the tuple of $u_{r_i}$ and the distinct
simple weights. More explicitly, its projections onto these simple
factors are onto and a subobject of a sum of pairwise nonisomorphic
simples is the sum of a subset. Write $R=\max_i r_i$. We obtain
\[
 \delta(s(e_I))=2R,\qquad
 \eta(s(e_I))=
 \begin{cases}2R&I=\{1,\ldots,n\},\\2L&\text{otherwise}.\end{cases}
\]
All pairs lift by taking fibre products over the unit, twisting
and pushing out in Nori motives and using exact realization.
The two cited minimum formulas apply. The $n$ singleton subsets
have meet corresponding to the whole set. Every proper nonempty
sublist still has two-way cost $2L-1$, but the full list has cost
$2R-1$. Increasing $L$ proves the assertion.
\end{proof}

The ingredients for a single block and the two numerical degree
formulas belong to \cite{chow}. The additional conclusion concerns
the order on several extensions and the simultaneous change in cost.
It makes no assertion about integral cycles or an Abel--Jacobi map
on a fixed variety.

\begin{cor}[A mixed Hodge version independent of the cycle input]\label{uuncond}
In rational mixed Hodge structures with polarizable graded pieces,
the same reverse inclusion orders occur with $\delta$ constant
and an arbitrarily large drop of $\eta$ at the meet of the $n$
generators. Each of these states maps to zero in the trace quotient.
\end{cor}
\begin{proof}
Use the rational Tate line $T_j$ of type $(-j,-j)$ with basis $u$
and, for each $j\ge1$, a rational space with basis $u,v$, weights
$-2j,0$ in that order. Give it the increasing weight filtration with
first step $\Q u$ and the decreasing Hodge filtration with
$F^1=0$, $F^0=\cdots=F^{1-j}=\C(v+\sqrt{-1}u)$ and $F^{-j}$ the
whole complex space. The two graded pieces have exactly the desired
pure structures. A splitting would give a rational lift of the unit
in $F^0$, which is impossible. These elementary nonzero classes
supply $\kappa$ and every $u_j$ in the construction above.
Only weights, nonvanishing and the endomorphism field of a Tate line
were used in the order and depth calculation. The last claim follows
from Theorem~\ref{uD}, since every class under discussion is nonsplit.
\end{proof}

\section{Which integral data must a rational comparison preserve?}\label{umatch}
Suppose a specified linear symmetric tensor equivalence identifies
two rational categories over $K=\operatorname{Frac}(O)$.
Transport along this equivalence and work on a common list of labelled
objects closed under sums, tensor products and duals. Suppose every
morphism space is finite-dimensional. An integral model here chooses
a full $O$-lattice in each morphism space, with unit endomorphisms
$O$, closed under composition and tensor product and containing the
structural maps including evaluations, coevaluations and biproduct
maps. The rational trace radical is $\Neg$ as before.

For every rational $t:\one\to X$ and model $M$ put
\[
 J_M(t)=\{\lambda t:\lambda\in M(X,\one)\}\subset K.
\]
This can be zero or a fractional ideal. These are labelled tests on
rational vectors, more information than an abstract ordered semiring.

\begin{thm}[Integral comparison]\label{ucompare}
Two models have identical ideals for all these tests if and only if
their morphism lattices have identical images modulo $\Neg$ on every
pair of objects. Equivalently one can just compare the predicates
$J_M(t)\subset O$ on all rational states. This identifies every
positive trace level under the specified comparison. If the rational
trace pairing is nondegenerate, it identifies the whole integral model.
\end{thm}
\begin{proof}
For each $X$ quotient $\ch(X,\one)$ and $\ch(\one,X)$ by their
annihilators for composition. The pairing on the quotients is perfect
by finite dimension. The predicate picks out precisely the inverse
image of the dual lattice of the image of $M(X,\one)$. Taking its
dual again recovers that image. Indeed in a basis of the lattice,
integrality against all basis elements is coordinatewise integrality
in the dual basis. For objects $A,B$ the rigidity isomorphism
\[
 \ch(A,B)\simeq\ch(A\otimes B^\vee,\one)
\]
and its inverse preserve each model. The opposite Hom space becomes
the dual test space and contraction is the trace of the composite.
This recovers exactly the asserted images on all pairs. Conversely
those images determine every scalar value set. The resulting images
are integral tensor categories inside the rational quotient. The
kernel of projection on each lattice lies in every $\Neg_m$, and
the $\pi^m$ test on an image is independent of its lift. Surjectivity
onto the images therefore gives identical trace levels. If $\Neg=0$,
the recovered lattices are the original ones.
\end{proof}

\begin{ex}[An invisible change of lattice]\label{uhidden}
Take $K=\Q_p$, $O=\Z_p$. Use tensor words, duals and sums in the
standard two-dimensional representation $U$ restricted from
$\operatorname{SL}_2$ to its upper unipotent subgroup. Use all
intertwiners for this subgroup. On $U$ choose either the standard
lattice or its image under $D=\operatorname{diag}(p^{-1},p)$, extend
the choice by the indicated operations, and take all rational maps
preserving the chosen lattices. This gives two models. The matrix
$D$ normalizes the subgroup, so on $X\to\one$ the second lattice is
the first acted on by $D$ in the dual representation.

Every invariant vector in such a word or its dual is a sum of
diagonal torus weight vectors of weights $\ge0$, using the torus
$\operatorname{diag}(a,a^{-1})$. For an elementary proof, the raising
operator $E$ kills each weight component $v$ by invariance and the
distinct weights after raising. With lowering operator $F$ and
$[E,F]$ acting by the weight $m$ on $v$, induction gives
$EF^jv=j(m-j+1)F^{j-1}v$. Taking the least $j>0$ with $F^jv=0$
for nonzero $v$ gives $m=j-1$. Such a $j$ exists by bounded weights.
Consequently invariant functionals and invariant vectors pair only
through weight zero. The action of $D$ there is trivial, so every
$J_M(t)$ agrees. Yet the matrix $p^{-2}E_{12}$ commutes with the
subgroup and preserves only the second lattice of $U$. The rational
identity comparison does not lift. Conjugation by $D$ gives a
different comparison, so the marking matters.
\end{ex}

One can remove this ambiguity with stronger fibre data. In a common
fibre functor test all rational vectors against all elements of each
dual object lattice, without requiring invariance. The same basis
argument recovers the object lattices. When integral morphisms are
exactly the rational ones preserving those lattices, this recovers
all morphisms even for mixed objects. The complex equivalence in
\cite{mixed} by itself does not specify such data. Nor do we assume
it identifies the category of simultaneous realizations of
Section~\ref{umeets}. The two applications have different hypotheses.

\subsection{A sharp comparison constant and normalized costs}
The comparison also admits a quantitative form. A rational
identification can preserve asymptotic costs even when it does not
preserve integral maps. For two models $M,M'$ write $\overline M$
and $\overline M'$ for their images in the rational trace quotient.
For a nonzero fractional ideal use the valuation $v(\pi^j O)=j$.
Define $c(A,B)$ as the least nonnegative integer $c$ for which
\[
 \pi^c\overline M(A,B)\subseteq\overline M'(A,B),
 \qquad
 \pi^c\overline M'(A,B)\subseteq\overline M(A,B).
\]
It exists since these are full lattices.

\begin{thm}[Comparison with bounded loss]\label{uloss}
Set $X=A\otimes B^\vee$. Then
\[
 c(A,B)=\max_{t:\one\to X,\ J_M(t)\ne0}
          |v(J_M(t))-v(J_{M'}(t))|,
\]
where the empty maximum is zero. Fix rational representatives
$y,x$ on tuples $(A_i),(B_i)$. Work modulo the rational trace
radical. Define $b_M(y,x)$ as the least $b\ge0$ for which local
maps in $\overline M(A_i,B_i)$ take $y$ to $\pi^b x$, with value
$\infty$ for impossibility. Both models give infinity together.
Otherwise
\[
 |b_M(y,x)-b_{M'}(y,x)|\le\sum_i c(A_i,B_i).
\]
The sum cannot be decreased in general. For tensor powers with
finite single-copy cost, if $\sum_i c(A_i^{\otimes j},B_i^{\otimes j})
=o(j)$, the two costs divided by $j$ converge to the same limit.
\end{thm}
\begin{proof}
Rigidity identifies the two map lattices with functional lattices on
$X$ modulo the annihilator. Take a simultaneous elementary divisor
basis $f_i$ in which they have bases $f_i$ and $\pi^{a_i}f_i$.
The least common loss is $\max_i|a_i|$. The inclusions bound the
differences of ideal valuations by this number. Representatives of
the dual basis give the individual differences $|a_i|$ by perfect
pairing in the rational quotient. Vanishing of the ideal is independent
of the full lattice chosen. This proves the first assertion, also
in dimension zero. Rescale each local witness by its own
$\pi^{c(A_i,B_i)}$ to transfer the comparison, then reverse the roles.
For powers, tensoring two lists of witnesses makes the minimum
subadditive. If $u_j$ denotes this minimum, division of $j$ into blocks
of a fixed length $k$ and a remainder gives $\limsup u_j/j\le u_k/k$,
so the limit equals the infimum. The displayed estimate now gives
equality of limits.

To see sharpness use labelled one-dimensional rational spaces with a
fixed basis on each letter, their duals, tensor words and sums. Use
all linear maps preserving the chosen lattices. Take distinct source
letters $A_i$ and targets $\one$, and prescribe nonnegative integers
$c_i$. The first model uses the basis lattice at each source and
the second uses $\pi^{-c_i}$ times that lattice, extending by duality
and tensor products. Let $y$ be the tensor of source basis vectors and
$x$ the unit. Then $c(A_i,\one)=c_i$ and the costs are zero and
$\sum_i c_i$. All spaces are trace separated.
\end{proof}

This theorem also applies to a prescribed returned state by adjoining
its local factors to the two lists of objects. Taking minima over a
common class of auxiliaries requires a uniform bound on the losses
for the enlarged objects. Equality of normalized costs alone cannot
force integral equality. For a transitive $G$-set of size $p$ with
permutation lattice $A$ and basis sum $y$, the invariant functional
ideal on $y^{\otimes j}$ is $pO$ for every $j\ge1$ over $\Z_p$.
Every orbit on tuples projects onto the first coordinate with equal
fibre sizes, and the constant tuples form an orbit of size $p$.
The lattice $Oy\oplus\ker(\epsilon:A\to O)$ in the same rational
space instead gives $O$ on every power by projection. Both normalized
costs tend to zero. This last example compares the marked vector
alone, without assuming sublinear loss for all other vectors.

\section{Limitations and questions}
The passage to the trace quotient and the pointed extraction have
different targets. The former can retain simple objects of larger
dimension. The latter recovers the group of all lines and supplies
no designation of a preferred Tate generator. The bound forty-five
controls the number of unit summands, while even one inclusion of
the unit can have an arbitrarily large target. Can the bound be
lowered? Can the individual coefficient strata of
Proposition~\ref{ufixed} be recognized without naming objects?
The interval description alone gives no reconstruction of higher
extension products.
\section{Code and reproducibility}
The computations here concern graded reconstruction. The arguments for the trace quotient and extensions use no numerical assumption.

The accompanying programs \path{flags_gpu.py} and \path{check.py}
test the formulas in Lemmas~\ref{marks} and~\ref{tri}.
The first uses a new integer kernel and the NVRTC loader adapted
from \path{weights_gpu32.py} in \cite{code}. For $q=2,3,5$ it enumerates
all $q^{12}$ ordered pairs of vectors of total dimension six per
vector, recording the nonzero block pairings and separating zero
marks. For $q=2,3,5,7$ it tests $q^{10}$ choices of a row and
two square matrices of size two, rejecting zero rows and singular
matrices. It evaluates the pairing after the basis changes using
the adjugate. Each run fits in unsigned 32-bit counters.
The independent CPU calculation counts
$(q^i-1)(q^i-q^{i-1})$ nonzero pairings in dimension $i$ and
$(q^2-1)(q^2-q)$ invertible matrices. The nonzero row count
for the ordinary pairing is $(q-1)^2$ in odd characteristic
and zero in characteristic two. For the alternating pairing it
is zero throughout. The full histograms agree. These tests over
prime fields supply no step of the general proof.

The additional script \path{frames_gpu.py} uses the loader in \path{flat_gpu.py} for a finite check of the two ratio identities in Section~\ref{pencils}. It examines ordered five-tuples on the projective line for
\[
 q\in\{2,3,4,5,7,8,11,16,17,23,31,32,37,43\}.
\]
Binary extensions use polynomial bases. On the NVIDIA RTX 3050 Laptop GPU with NVRTC 12.9, 250,188,360 tuples with distinct entries out of 328,466,083 tuples gave zero discrepancies. The file \path{frames.jsonl} stores the run. The CPU test \path{check_frames.py} verifies histogram hashes against the orbit size $q(q^2-1)$ for every ordered pair $x\ne y$ outside $0,1$ and checks the two missing-partner rules. For $q=4$ this run includes the full projective line, which is excluded from Lemma~\ref{pmark}. It tests the coordinate formulas only. No count enters the proof.

The paper and its reproducibility supplement are archived together
at Zenodo \cite{archive}, DOI \href{https://doi.org/10.5281/zenodo.25908749}{10.5281/zenodo.25908749}. The supplement
includes the programs, reference outputs and instructions for
running the checks in a clean working directory.

\section*{Provenance statement}
OpenAI ChatGPT and Codex assisted with the mathematical arguments, writing and computational checks. The arguments are presented for independent review. No formal verification is claimed.

\end{document}